\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,textwidth=151mm,top=26.5mm,bottom=27.5mm,headheight=23pt,headsep=12pt,footskip=24pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[noBBpl]{mathpazo}
\usepackage[scaled=.90]{helvet}

\usepackage{booktabs,enumitem,microtype,xcolor,titlesec,fancyhdr}
\usepackage[unicode,pdfencoding=auto]{hyperref}
\definecolor{ink}{HTML}{121F2B}
\definecolor{accent}{HTML}{005C58}
\definecolor{subtle}{HTML}{43596A}
\definecolor{rulecol}{HTML}{ABBFBE}
\hypersetup{
  pdftitle={Ruzsa's conjecture on congruence-preserving sequences},
  pdfsubject={Primary pseudo-polynomials and the sharp growth threshold},
  pdfkeywords={primary pseudo-polynomials, congruence-preserving functions, finite differences, Lean},
  colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent,
  bookmarksnumbered=true,bookmarksopen=true,bookmarksopenlevel=1,pdfdisplaydoctitle=true}
\newcommand{\paperbyline}{Churui Shen}
\newcommand{\paperbreak}{\par\newpage}
\newcommand{\shorttitle}{Ruzsa's conjecture on congruence-preserving sequences}
\newcommand{\paperdate}{21 December 2026}
\renewcommand{\headrulewidth}{0.4pt}
\renewcommand{\headrule}{\hbox to\headwidth{\color{rulecol}\leaders\hrule height \headrulewidth\hfill}}
\fancypagestyle{opening}{\fancyhf{}\renewcommand{\headrulewidth}{0pt}\fancyfoot[C]{\small\sffamily\color{subtle}\thepage}}
\setlist{itemsep=2pt,topsep=4pt,parsep=1pt,leftmargin=1.9em}
\titleformat{\section}{\color{ink}\large\bfseries}{\textcolor{accent}{\thesection}}{.75em}{}
\titleformat{\subsection}{\color{ink}\normalsize\bfseries}{\textcolor{accent}{\thesubsection}}{.65em}{}
\titlespacing*{\section}{0pt}{14pt plus 2pt minus 2pt}{6pt}
\titlespacing*{\subsection}{0pt}{10pt plus 1pt minus 2pt}{4pt}
\newtheoremstyle{statement}{7pt plus 1pt}{5pt plus 1pt}{\itshape}{}%
  {\normalfont\bfseries\color{accent}}{.}{.5em}{\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont\color{ink}(#3)}}
\theoremstyle{statement}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\numberwithin{equation}{section}
\newcommand{\N}{\mathbb N}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\Qx}{\Q(x)}
\newcommand{\Zs}{\Z[[x]]}
\newcommand{\UU}{\mathcal U}
\newcommand{\TT}{\mathcal T}
\newcommand{\LL}{\mathcal L}
\newcommand{\B}{\mathcal B}
\newcommand{\lc}{\operatorname{lc}}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\adj}{\operatorname{adj}}
\newcommand{\sref}[1]{Section~\ref{#1}}
\newcommand{\lem}[1]{Lemma~\ref{#1}}
\newcommand{\prop}[1]{Proposition~\ref{#1}}
\newcommand{\thm}[1]{Theorem~\ref{#1}}
\newcommand{\lead}[1]{\par\smallskip\noindent\textbf{#1}\enspace}
\newcommand{\source}[2]{\href{https://doi.org/#1}{#2}}
\newcommand{\file}[1]{\mbox{\texttt{#1}}}
\newcommand{\tabhead}[1]{{\small\sffamily\bfseries\color{accent}#1}}
\newcommand{\divider}{\par\noindent{\color{rulecol}\rule{\linewidth}{0.5pt}}\par}
\begin{document}
\color{ink}
\setlength\abovedisplayskip{7pt plus 2pt minus 2pt}
\setlength\belowdisplayskip{7pt plus 2pt minus 2pt}
\setlength\abovedisplayshortskip{3pt plus 1pt}
\setlength\belowdisplayshortskip{5pt plus 1pt minus 1pt}
\thispagestyle{opening}
\pdfbookmark[1]{Title and abstract}{start}
\noindent{\footnotesize\sffamily\bfseries\color{accent}NUMBER THEORY\hfill
  \normalfont\footnotesize\sffamily\color{subtle}Working paper\quad\textperiodcentered\quad\paperdate}\par
\vspace{-3pt}\divider
\vspace{5pt}
\begin{center}
{\fontsize{22.5pt}{27.5pt}\selectfont\bfseries Ruzsa's conjecture on\\
congruence-preserving sequences\par}
\ifx\paperbyline\empty\else\vspace{5pt}{\large\paperbyline\par}\fi
\end{center}
\vspace{2pt}
\begin{list}{}{\leftmargin=1.5em\rightmargin=1.5em\topsep=1pt}
\item\small
\textbf{Abstract.}
Let $(a_n)_{n\ge0}$ be an integer sequence with
$a_{n+p}\equiv a_n\pmod p$ for every prime $p$ and every $n\ge0$.
We prove that if $\limsup |a_n|^{1/n}<e$, then a single polynomial in
$\Q[T]$ takes the values $a_n$ at all nonnegative integers.
This proves the prime-step form of Ruzsa's conjecture.
The series of initial differences
$\sum_{n\ge0}(\Delta^n a)_0x^n$ reduces modulo each prime $p$ to a
polynomial of degree less than $p$. We bound its degree by a fixed
constant for infinitely many primes.
The key is to maximize the degree in a larger family of series.
The operators $\theta=x\,d/dx$ and $\binom{\theta}{p}$ read two
base-$p$ digits of this maximum. A fixed differential system forces it
to agree modulo $p^2$ with one of finitely many rational numbers.
A linear bound in $p$ then turns the congruence into equality.
We also give an example at the sharp endpoint and a Lean~4 formalization.
\end{list}
\vspace{4pt}

\section{Introduction}\label{sec:intro}
Every polynomial $P\in\Z[T]$ gives an integer sequence $a_n=P(n)$ with
\begin{equation}\label{eq:all}
        a_{n+k}\equiv a_n\pmod k\qquad(n\ge0,\ k\ge1).
\end{equation}
Some integer sequences satisfy \eqref{eq:all} without agreeing with any
polynomial. How slowly can such a sequence grow? Ruzsa \cite{Ruzsa} proposed that the threshold should be $e$.
We prove the stronger assertion in which only prime steps are tested.

Write $\N=\{0,1,\ldots\}$ and $\rho(a)=\limsup_{n\to\infty}|a_n|^{1/n}$.
Following Delaygue and Rivoal \cite{DR}, we call $a\colon\N\to\Z$ a
\emph{primary pseudo-polynomial} if
\begin{equation}\label{eq:primary}
        a_{n+p}\equiv a_n\pmod p\qquad(n\ge0,\ p\text{ prime}).
\end{equation}

\begin{theorem}[Prime steps]\label{thm:primary}
If $a$ satisfies \eqref{eq:primary} and $\rho(a)<e$, there is a polynomial
$P\in\Q[T]$ such that $a_n=P(n)$ for every $n\in\N$.
\end{theorem}

\begin{corollary}[Ruzsa's conjecture]\label{cor:ruzsa}
Every sequence satisfying \eqref{eq:all} and $\rho(a)<e$ is polynomial.
For each of the conditions \eqref{eq:all} and \eqref{eq:primary}, the least
possible value of $\rho(a)$ for a nonpolynomial sequence is $e$.
\end{corollary}

Theorem~\ref{thm:primary} gives the lower bound, and the construction
in \sref{sec:endpoint} attains it even under \eqref{eq:all}.
To see why restricting to prime steps strengthens the result, take
$a_n=6\binom n4$. Both $2$ and $3$ divide every term, and $4!$ is invertible modulo every larger prime. Thus \eqref{eq:primary}
holds, but \eqref{eq:all} fails since $a_4-a_0=6$ is not divisible by $4$.

\lead{Earlier results.}
Hall \cite{Hall} and Ruzsa \cite{Ruzsa} independently obtained the
threshold $e-1$ for \eqref{eq:all}. Perelli and Zannier \cite{PZ} reached
$e^{0.66}$ and showed that \eqref{eq:primary} together with $\rho(a)<e$
forces a linear recurrence with polynomial coefficients. Zannier
\cite{Zannier} reached $e^{0.75}$. Delaygue and Rivoal
\cite[Conjectures~1 and~2]{DR} discuss both forms of the conjecture.
Delaygue \cite[Theorem~1.1]{Delaygue} proved the prime-step assertion at
the full threshold under the extra condition that $\sum a_nz^n$ has at
most two singular directions at the origin.

\newpage
\subsection{The loss in the direct difference estimate}\label{sec:difference}
Put $\Delta a_n=a_{n+1}-a_n$ and $b_j=(\Delta^j a)_0$. Newton inversion gives
\begin{equation}\label{eq:newton}
     b_j=\sum_{i=0}^j(-1)^{j-i}\binom ji a_i,
     \qquad a_n=\sum_{j=0}^n\binom nj b_j .
\end{equation}
Indeed, if $E$ denotes the shift, expand $\Delta^j=(E-1)^j$ and
$E^n=(1+\Delta)^n$. Thus $a$ is polynomial exactly when $b_j$ is eventually zero.
Differencing lowers the degree, and a terminating Newton sum is polynomial.

For each prime $p$, the binomial theorem gives
$\Delta^p\equiv E^p-1\pmod p$. By \eqref{eq:primary}, every term of
$\Delta^p a$ is a multiple of $p$. Further differencing preserves this
property, so
\begin{equation}\label{eq:div}
            \prod_{p\le j}p\ \mid\ b_j .
\end{equation}
Throughout the paper $p$ denotes a prime. By the prime
number theorem, the product in \eqref{eq:div} is $e^{j+o(j)}$.
If $|a_n|\le C\lambda^n$ for some $\lambda>0$, then $|b_j|\le C(1+\lambda)^j$.
For $\lambda<e-1$ the two estimates force $b_j=0$ for all large $j$.
Taking absolute values in \eqref{eq:newton} has cost us exactly the
gap between $e-1$ and $e$.

\subsection{The degree to be bounded}\label{sec:target}
We work with the series of differences
\[
                   g(x)=\sum_{n\ge0} b_n x^n\in\Zs .
\]
A bar denotes coefficientwise reduction modulo $p$. Equation \eqref{eq:div} says that $\bar g$ is a polynomial
of degree at most $p-1$. We set $\deg 0=-\infty$ throughout.

Our goal is to find a fixed $D$ such that
\begin{equation}\label{eq:uniform}
               \deg\bar g\le D\quad\text{for infinitely many primes }p.
\end{equation}
Indeed, for each fixed $n>D$, the integer $b_n$ would then have infinitely
many prime divisors unless it were zero. We are free to discard primes as long as the bound on
the remaining infinite set is uniform.

\lead{Why work with $g$?}
If $f(z)=\sum a_nz^n$, then \eqref{eq:newton} gives
\[
        g(x)=\frac{1}{1+x}f\!\left(\frac{x}{1+x}\right),
        \qquad f(z)=\frac{1}{1-z}g\!\left(\frac{z}{1-z}\right).
\]
Both identities hold for formal power series. Periodicity gives
$\bar f(z)=(\sum_{j<p}\bar a_j z^j)/(1-z)^p$ in characteristic $p$.
The change of variable sends the possible pole at $z=1$ to infinity.
In fact, if $\bar g$ has degree $m\ge0$, the second identity shows that
$\bar f$ has a pole of order exactly $m+1$ at $1$. This explains why
information at infinity will be useful.

\lead{Plan of proof.} We give the degree argument first, then construct its inputs.
\begin{center}
\small\renewcommand{\arraystretch}{1.23}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}ll@{}}
\toprule
\tabhead{Sections} & \tabhead{Purpose}\\
\midrule
\ref{sec:peak} & Use two base-$p$ digits to turn a linear bound into a constant bound.\\
\ref{sec:system}--\ref{sec:prime} & Deduce the linear bound from a differential equation and its denominators.\\
\ref{sec:rank}--\ref{sec:split} & Construct the equation and prove the required denominator estimates.\\
\bottomrule
\end{tabular*}
\end{center}

\newpage
\section{How a second base-\texorpdfstring{$p$}{p} digit bounds the degree}\label{sec:peak}

The Euler operator $\theta=x\,d/dx$ acts on $x^n$ by multiplication by $n$.
We shall also use the binomial operators
\begin{equation}\label{eq:divided}
     \B_j=\binom{\theta}{j}=\frac{x^j}{j!}\frac{d^j}{dx^j},\qquad
     \B_j\!\left(\sum_{n\ge0}u_nx^n\right)
                =\sum_{n\ge0}\binom nj u_nx^n .
\end{equation}
Here $\binom T0=1$ and
$\binom Tj=T(T-1)\cdots(T-j+1)/j!$ for $j\ge1$.
These operators preserve integer coefficients. In particular $\B_p$ is
defined on integer series before any reduction modulo $p$.

If $m=m_0+pm_1+\cdots$ is written in base $p$, the eigenvalues of
$\theta$ and $\B_p$ on $x^m$ satisfy
\[
             m\equiv m_0,\qquad \binom mp\equiv m_1\pmod p .
\]
For the second identity, compare coefficients of $z^p$ in
$(1+z)^m\equiv(1+z)^{m_0}(1+z^p)^{\lfloor m/p\rfloor}\pmod p$.

\begin{figure}[!ht]
\refstepcounter{figure}\label{fig:digits}
\centering
\begingroup
\sffamily
\setlength{\unitlength}{.95\linewidth}\divide\unitlength by 424\relax
\begin{picture}(424,73)
  \color{subtle}
  \linethickness{.65pt}
  \put(23,52){\line(1,0){378}}
  \linethickness{.5pt}
  \multiput(23,50)(14,0){28}{\line(0,1){4}}
  \put(65,52){\color{accent}\circle*{7}}
  \multiput(163,52)(98,0){3}{\color{white}\circle*{7}}
  \multiput(163,52)(98,0){3}{\circle{7}}
  \put(65,64){\makebox(0,0)[b]{\large\bfseries\color{accent}3}}
  \put(163,64){\makebox(0,0)[b]{\large\bfseries\color{ink}10}}
  \put(261,64){\makebox(0,0)[b]{\large\bfseries\color{ink}17}}
  \put(359,64){\makebox(0,0)[b]{\large\bfseries\color{ink}24}}
  \footnotesize
  \put(23,37){\makebox(0,0)[b]{0}}
  \put(107,37){\makebox(0,0)[b]{6}}
  \put(121,37){\makebox(0,0)[b]{7}}
  \put(205,37){\makebox(0,0)[b]{13}}
  \put(219,37){\makebox(0,0)[b]{14}}
  \put(303,37){\makebox(0,0)[b]{20}}
  \put(317,37){\makebox(0,0)[b]{21}}
  \put(401,37){\makebox(0,0)[b]{27}}
  \linethickness{.75pt}
  \put(23,31){\color{accent}\line(1,0){84}}
  \put(23,31){\color{accent}\line(0,1){3}}
  \put(107,31){\color{accent}\line(0,1){3}}
  \multiput(121,31)(98,0){3}{\line(1,0){84}}
  \multiput(121,31)(98,0){3}{\line(0,1){3}}
  \multiput(205,31)(98,0){3}{\line(0,1){3}}
  \put(65,16){\makebox(0,0)[b]{\bfseries\color{accent}second digit\enspace 0}}
  \put(163,16){\makebox(0,0)[b]{second digit\enspace 1}}
  \put(261,16){\makebox(0,0)[b]{second digit\enspace 2}}
  \put(359,16){\makebox(0,0)[b]{second digit\enspace 3}}
\end{picture}%
\endgroup
\par\noindent\begin{minipage}{.95\linewidth}
\small\textbf{Figure \thefigure.}\enspace
The indices $3,10,17,24$ all give the first digit $3$ in base $7$.
The residues of $\binom m7$ are $0,1,2,3$, respectively.
Only $m=3$ has second digit zero.
\end{minipage}
\end{figure}

We will need the same comparison between a nonnegative integer and
a rational number. For example, $m=p-1$ agrees with $-1$ modulo $p$,
yet $\binom{p-1}{p}=0$ and $\binom{-1}{p}=(-1)^p$.

\begin{lemma}[Two digits]\label{lem:digits}
Let $\alpha\in\Q$ have denominator prime to $p$, and let $m\in\N$.
Then $\binom{\alpha}{p}$ also has denominator prime to $p$. If
\[
                m\equiv\alpha\pmod p,\qquad
                \binom mp\equiv\binom{\alpha}{p}\pmod p,
\]
then $m\equiv\alpha\pmod{p^2}$.
\end{lemma}

\begin{proof}
Work in $\Z_{(p)}$, the ring of rationals with denominator prime to $p$.
Write $f(T)=\prod_{i=0}^{p-1}(T-i)$. One factor of $f(\alpha)$ is
divisible by $p$, and $p!$ contains exactly one factor of $p$.
This proves the assertion about the denominator. The binomial congruence
gives $p^2\mid f(m)-f(\alpha)$. Factor
$f(S)-f(T)=(S-T)h(S,T)$ in $\Z[S,T]$. Since $m\equiv\alpha\pmod p$,
\[
              h(m,\alpha)\equiv f'(m)\equiv-1\pmod p,
\]
where the last equality follows from $f(T)\equiv T^p-T\pmod p$.
Thus $h(m,\alpha)$ is a unit, and $p^2$ divides $m-\alpha$ in
$\Z_{(p)}$.
\end{proof}

\subsection{Enlarging the family before taking the maximum}

The series $\bar g$ itself has degree below $p$. We will place $g$
in a larger family whose reductions can have degree greater than $p$.
The benefit is that we can act on the family by operators that would
otherwise take us away from $g$.

Write $\mathcal D_p=\Z[T,\binom Tp]\subset\Q[T]$ for the ring generated
by $T$ and $\binom Tp$ over $\Z$. Every $F\in\mathcal D_p$ takes integer
values on $\N$, so $F(\theta)$ acts on an integer series by multiplying
its $n$th coefficient by $F(n)$.

\paperbreak
\begin{proposition}[Maximal-degree criterion]\label{prop:max}
Fix a polynomial $\Phi(T)=\prod_{\nu=1}^s(T-\alpha_\nu)$ with
$\alpha_\nu\in\Q$, allowing repeated roots. Suppose that for infinitely
many primes $p$ there is a family $\UU_p\subset\Zs$ such that
\begin{enumerate}[label=\textup{(\roman*)}]
\item $g\in\UU_p$.
\item Every $u\in\UU_p$ reduces to a polynomial of degree at most $C_0p$,
with $C_0$ independent of $p$ and $u$.
\item Whenever $u\in\UU_p$ and $F\in\mathcal D_p$ is divisible by
$\Phi$ in $\Q[T]$, one has $x F(\theta)u\in\UU_p$.
\end{enumerate}
Then $g$ is a polynomial.
\end{proposition}

\begin{proof}
Let $D\ge1$ bound $|a|$ and $b$ for every root
$\alpha_\nu=a/b$ in lowest terms with $b>0$. Take $p$ in the given set so large
that
\[
                  p>D,\qquad D(C_0p+1)<p^2 .
\]
If $\bar g=0$ the degree bound already holds at $p$. Otherwise the
set of degrees of nonzero reductions in $\UU_p$ is nonempty by (i)
and bounded by (ii). Choose $u\in\UU_p$ whose reduction has the largest
degree $m$. In particular $\deg\bar g\le m$.

If $\Phi\mid F$ for $F\in\mathcal D_p$ and $p\nmid F(m)$, the coefficient of $x^m$ in
$F(\theta)u$ survives modulo $p$. All higher coefficients still vanish
modulo $p$. Consequently
\[
             \deg\overline{xF(\theta)u}=m+1,
\]
contrary to maximality. Thus $p\mid F(m)$ for every such $F$.

We claim that $m\equiv\alpha_\nu\pmod{p^2}$ for some $\nu$.
Otherwise \lem{lem:digits} gives, for each $\nu$, an index
$j_\nu\in\{1,p\}$ for which the binomial values at $m$ and
$\alpha_\nu$ differ modulo $p$. Write
$\binom{\alpha_\nu}{j_\nu}=c_\nu/d_\nu$ in lowest terms. Then
\[
              F(T)=\prod_{\nu=1}^s
                  \left(d_\nu\binom T{j_\nu}-c_\nu\right)
\]
belongs to $\mathcal D_p$ and $p\nmid F(m)$. Its $\nu$th factor vanishes
at $\alpha_\nu$, so $\Phi\mid F$, including multiplicities.
This gives the desired contradiction. The point of taking a separate
factor for each root is that the first digit may separate one root from
$m$ while only the second digit separates another.

For the resulting root $\alpha_\nu=a/b$ we have
\[
             p^2\mid bm-a,\qquad |bm-a|\le D(C_0p+1)<p^2 .
\]
It follows that $m=a/b\le D$. Thus $\deg\bar g\le D$ at every sufficiently
large prime in our set. The argument following \eqref{eq:uniform} finishes the proof.
\end{proof}

\lead{The rank-one case.}
For $a_n=n(n-1)$ we have $g=2x^2$. Take $\Phi(T)=T-2$ and let
$\UU_p$ consist of the integer polynomials of degree at most two.
The equation $F(2)=0$ kills the quadratic term, leaving room for one
multiplication by $x$. In the general case a matrix replaces the number
$2$. The degree bound will come from a different source.

\section{The differential system and the action at infinity}\label{sec:system}

Assume from now on that $g\ne0$, as the case $g=0$ is immediate.
All power series are formal.
We regard $\Qx$ as a subfield of the Laurent series field $\Q((x))$
by expansion at zero. This convention permits division by a polynomial
whose constant term is zero.

\paperbreak
\begin{proposition}[Structure of the difference series]\label{prop:structure}
Under the hypotheses of \thm{thm:primary}, suppose $g\ne0$.
There exist $r\ge1$, a nonzero $Q\in\Z[x]$ of degree $q$, and a matrix
$C\in M_r(\Z[x])$ with the following properties.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The entries of $Y=(g,\theta g,\ldots,\theta^{r-1}g)^{\rm t}$
are linearly independent over $\Qx$, and
\begin{equation}\label{eq:sys}
                  Q\theta Y=CY,\qquad \deg C_{ij}\le q .
\end{equation}
\item There is a constant $c>0$ such that for each integer $L\ge1$ one can
choose an integer $1\le d_L\le e^{cL}$ and rows $W_j\in\Z[x]^{1\times r}$ with
\begin{equation}\label{eq:common}
  H\B_jg=W_jY,\qquad H=d_LQ^L,\qquad \deg W_j\le Lq
                    \quad(0\le j\le L).
\end{equation}
The degree of a row is the largest degree of its entries.
\item The matrix $A=([x^q]C)/\lc Q$ is annihilated by a product
$\Phi(T)=\prod_{\nu=1}^s(T-\alpha_\nu)$ with $\alpha_\nu\in\Q$.
Here $\lc Q$ denotes the leading coefficient of $Q$.
\end{enumerate}
\end{proposition}

We prove this proposition in Sections~\ref{sec:rank}--\ref{sec:split}.
First we use (a) and (c) to make room for multiplication by $x$.
In \sref{sec:prime}, condition (b) will bound degrees modulo $p$.

\subsection{Values at infinity}

Let $\mathcal R$ be the ring of rational functions $P/Q^h$ with
$h\ge0$, $P\in\Q[x]$ and $\deg P\le hq$. Each such function has a
finite value at infinity, namely
\[
                 (P/Q^h)(\infty)=\frac{[x^{hq}]P}{(\lc Q)^h}.
\]
Only rational functions will be evaluated at infinity.
No continuation or convergence of $g$ or $Y$ there is required.

Define a class of integer series
\[
 \TT=\{u\in\Zs:\ u=U Y\text{ for a row }U\in\mathcal R^{1\times r}\}.
\]
Independence of the entries of $Y$ gives a unique $U$ for each $u$.
Put $\lambda(u)=U(\infty)$. In particular $\lambda(g)=e_0$, the first
coordinate row. Indices start at zero.

\begin{lemma}[Effect of a polynomial in the Euler operator]\label{lem:top}
Let $F\in\Q[T]$ take integer values on $\N$. For $u\in\TT$,
\[
       F(\theta)u\in\TT,\qquad \lambda(F(\theta)u)=\lambda(u)F(A).
\]
In particular, $\Phi\mid F$ implies $xF(\theta)u\in\TT$.
\end{lemma}

\begin{proof}
By the product rule,
\begin{equation}\label{eq:theta-row}
              \theta(UY)=\big(\theta U+UC/Q\big)Y .
\end{equation}
By \eqref{eq:sys} every entry of $C/Q$ lies in $\mathcal R$.
Also, $\theta$ preserves $\mathcal R$, since
$\theta(P/Q^h)=(Q\theta P-hP\theta Q)/Q^{h+1}$. In the coordinate $z=1/x$
the operator is $-z\,d/dz$, so $(\theta U)(\infty)=0$.
Thus the operation on the row at infinity is right multiplication by $A$.
Iterate \eqref{eq:theta-row} and take rational linear combinations.
The resulting series has integral coefficients because $F(n)$ is integral
for every $n\ge0$.

If $\Phi\mid F$, then $F(A)=0$. Over a common denominator $Q^h$,
the row of $F(\theta)u$ now has numerator degrees strictly below $hq$.
Multiplication by $x$ therefore preserves the required bound.
\end{proof}

\paperbreak
\section{Choosing a prime and bounding the degree}\label{sec:prime}

The condition $u\in\TT$ controls the rational coefficients in the
expansion of $u$ on $Y$. It gives no immediate bound on $\deg\bar u$.
For that we need a second basis, chosen with one prime in mind.

\subsection{A prime with a small denominator valuation}

For a nonzero integer $d$, let $v_p(d)$ be the exponent of $p$ in $d$.
We need $p$ large relative to $L$ and $v_p(d_L)$ small relative to $L/p$.
We use $\log d_L=O(L)$ and the prime number theorem in the form
$\vartheta(y)=\sum_{p\le y}\log p\sim y$.

\begin{lemma}[Choice of prime]\label{lem:good}
There is a constant $\delta>0$ such that for every sufficiently large $L$
there is a prime $p$ satisfying
\begin{equation}\label{eq:pick}
  p\ge\delta L,\quad p>r,\quad p\nmid\lc Q,\qquad
           (v_p(d_L)+1)p(r+2)\le L .
\end{equation}
\end{lemma}

\begin{proof}
Set $\beta=1/(2(r+2))$. For fixed $0<\delta<\beta$ and $L$ large,
all primes in $(\delta L,\beta L]$ exceed $r$ and avoid $\lc Q$.
If the last inequality of \eqref{eq:pick} fails throughout the interval,
then $v_p(d_L)>L/(2p(r+2))$ there. It follows that
\[
 cL\ge\log d_L\ge
      \frac{L}{2(r+2)}\sum_{\delta L<p\le\beta L}\frac{\log p}{p}.
\]
The sum can be made larger than $2c(r+2)$ for all large $L$.
Indeed, take $\delta=\beta/2^J$ for a sufficiently large fixed $J$.
Each of the $J$ intervals $(y,2y]$ contributes at least
$(\vartheta(2y)-\vartheta(y))/(2y)$, which tends to $1/2$.
\end{proof}

\subsection{Choosing the rows}
Fix $L,p$ as in \eqref{eq:pick}, and take $H$ and $W_j$ from
\eqref{eq:common}. For $0\ne f\in\Z[x]$, define $v_p(f)$ as the
minimum of the valuations of its nonzero coefficients. Then
$v_p(fh)=v_p(f)+v_p(h)$ for $f,h\ne0$. Indeed, after removing the
common powers of $p$ from each polynomial, their reductions have nonzero
product in $\F_p[x]$. We use $v_p(0)=+\infty$.

For $r-1\le\ell\le L$ let $s_\ell$ be the least $p$-valuation of a
determinant formed by $r$ rows among $W_0,\ldots,W_\ell$. The first $r$ rows give
\begin{equation}\label{eq:budget}
                  0\le s_\ell\le r v_p(d_L).
\end{equation}
To see this, recall that any polynomial $P(T)$ of degree at most $k$
taking integer values on $\N$ is an integer linear combination of
$\binom T0,\ldots,\binom Tk$. Its coefficients are the initial
differences of $P$, by \eqref{eq:newton}. Apply this observation to
$T^i$ for $0\le i<r$. It expresses $H\theta^i g$ as an integer combination
of the $W_jY$ for $j\le i$. By independence of $Y$, the rows of $H I_r$
are therefore integer combinations of $W_0,\ldots,W_{r-1}$.
Taking determinants shows that the determinant of the matrix
with rows $W_0,\ldots,W_{r-1}$ divides $H^r$.
Since $p\nmid\lc Q$, this proves \eqref{eq:budget}.

The integers $s_\ell$ are nonincreasing. Consider
$s_p,s_{2p},s_{3p},\ldots$. There can be at most $r v_p(d_L)$ strict
decreases. By \eqref{eq:pick} the list extends at least to
$s_{(r v_p(d_L)+2)p}$. Consequently there is a multiple $K$ of $p$ with
\begin{equation}\label{eq:flat}
                    p\le K,\qquad K+p\le L,\qquad s_K=s_{K+p}.
\end{equation}
Choose indices $k_i\le K$ attaining $s_K$ and let $M$ be the square
matrix with rows $W_{k_i}$. Define the column $Z$ by $Z_i=\B_{k_i}g$.
Then $\det M\ne0$, $HZ=MY$, and $Z$ has independent entries over $\Qx$.

\paperbreak
\subsection{Why an extra block of \texorpdfstring{$p$}{p} rows suffices}

Let $\LL_p$ consist of all $u\in\Zs$ admitting a representation
\begin{equation}\label{eq:base}
        h u=VZ,\qquad h\in\Z[x],\quad \bar h\ne0,\quad
                          V\in\Z[x]^{1\times r}.
\end{equation}
This class is closed under addition and multiplication by integer
polynomials. Moreover, if $\bar h\ne0$ and $hu\in\LL_p$ for an integer
series $u$, then $u\in\LL_p$. Simply include $h$ in the denominator.

\begin{lemma}[Stability]\label{lem:stable}
The class $\LL_p$ contains $\B_jg$ for $0\le j\le K+p$.
If $u\in\LL_p$, then $\B_j u\in\LL_p$ for all $0\le j\le p$.
\end{lemma}

\begin{proof}
Let $M_{i,j}$ denote $M$ with row $i$ replaced by $W_j$.
For $j\le K+p$, \eqref{eq:flat} implies $v_p(\det M_{i,j})\ge s_K$.
Expand $W_j$ in the rows of $M$ by Cramer's rule, evaluate on $Y$,
and cancel $H$ to obtain
\[
        \frac{\det M}{p^{s_K}}\B_jg
           =\sum_{i=0}^{r-1}\frac{\det M_{i,j}}{p^{s_K}} Z_i .
\]
The determinant quotients lie in $\Z[x]$, and $v_p(\det M)=s_K$
makes the one on the left nonzero modulo $p$.

For stability, use the product rule
\begin{equation}\label{eq:leibniz}
                 \B_j(fu)=\sum_{a=0}^j(\B_a f)(\B_{j-a}u)
\end{equation}
obtained by taking the coefficient of $t^j$ in $f(x(1+t))u(x(1+t))$.
Also, expanding $\binom Tj\binom Tk$ in the binomial basis expresses
$\B_j\B_k$ as an integer linear combination of $\B_l$ for $l\le j+k$.

Hence $\B_j Z_i\in\LL_p$ for $j\le p$, since $k_i+j\le K+p$.
If $hu=VZ$, the product rule gives $\B_j(hu)=\B_j(VZ)\in\LL_p$ for
$j\le p$. Applying \eqref{eq:leibniz} on the left, we obtain by induction
\[
       h\B_j u=\B_j(hu)-\sum_{l=1}^j(\B_l h)(\B_{j-l}u)\in\LL_p .
\]
Cancel $h$ to finish the induction.
\end{proof}

The conclusion holds for every element of $\LL_p$. We may therefore
apply $\B_p$ repeatedly without using any rows beyond $K+p$.

\subsection{The intersection of the two classes}\label{sec:intersection}

We now take the family in \prop{prop:max} to be
\begin{equation}\label{eq:family}
             \UU_p=\{u\in\TT\cap\LL_p:\bar u\in\F_p[x]\}.
\end{equation}
The last condition explicitly requires the reduction to terminate.
For instance, the denominator $1-x$ stays nonzero modulo every prime,
but its reciprocal still has infinitely many nonzero coefficients.

As $g\in\TT$ and $\B_0g=g\in\LL_p$, \eqref{eq:div} gives $g\in\UU_p$.
If $u\in\UU_p$, $F\in\mathcal D_p$ and $\Phi\mid F$, then
$x F(\theta)u$ belongs to $\TT$ by \lem{lem:top}. It belongs to $\LL_p$
by \lem{lem:stable}, since $\mathcal D_p$ uses just the two operators
$\B_1=\theta$ and $\B_p$, together with integer linear combinations
and composition. Acting diagonally preserves the vanishing of all
coefficients above a given index modulo $p$, and the factor $x$ raises
that index by one. Thus \eqref{eq:family} satisfies conditions (i) and
(iii) of \prop{prop:max}.

\paperbreak
\subsection{Bounding the degrees in the intersection}

The defining restrictions on the two denominators play different
roles. A denominator such as $1+px$ is allowed in \eqref{eq:base}.
It survives reduction, but its degree drops. In the representation on
$Y$, the polynomial denominator $Q^h$ keeps its degree because
$p\nmid\lc Q$. Its accompanying integer factor, however, might disappear
modulo $p$. The next proof shows how the two representations compensate
for each other.

\begin{lemma}[Degree bound]\label{lem:degree}
Every $u\in\UU_p$ satisfies
\[
          \deg\bar u\le p-1+rLq .
\]
\end{lemma}

\begin{proof}
Assume $\bar u\ne0$. Write the row of $u$ on $Y$ over a common
denominator $s=Q^k$. Clearing rational constants gives a nonzero
integer $c_1$ and a row $P$ over $\Z[x]$ such that
\[
        c_1 s u=P Y,\qquad \deg P\le\deg s,\qquad p\nmid\lc s .
\]
By $HZ=MY$ we obtain
\begin{equation}\label{eq:cramer}
        A_1 s u=RZ,\qquad A_1=c_1\det M,\qquad R=H P\adj M .
\end{equation}
Indeed, $\adj M$ is the adjugate of $M$, and $\det(M)Y=H(\adj M)Z$.
Each entry of $\adj M$ has degree at most $(r-1)Lq$ as it is an
$(r-1)$-row minor up to sign. Hence
\[
            \deg R\le Lq+\deg s+(r-1)Lq=\deg s+rLq .
\]

Every coefficient of $A_1$ might be divisible by $p$. If we reduced
\eqref{eq:cramer} at this stage, we might merely obtain $0=0$.
Use the second representation $hu=VZ$, with $\bar h\ne0$, to write
$hRZ=A_1sVZ$. The entries of $Z$ are independent over $\Qx$, so
\[
                            hR=A_1sV .
\]
Since $v_p(h)=0$, every entry of $R$ is divisible by $p^{v_p(A_1)}$.
Cancel this power in \eqref{eq:cramer}, writing $A_1'$ and $R'$ for the
quotients. We can now reduce to get
\[
                    \overline{A_1'}\,\bar s\,\bar u=\overline{R'}\,\bar Z .
\]
The left side has degree at least $\deg s+\deg\bar u$ since
$\overline{A_1'}\ne0$ and $\deg\bar s=\deg s$. On the right, every
$\overline{Z_i}$ has degree at most $p-1$, as $Z_i=\B_{k_i}g$.
Hence
\[
          \deg s+\deg\bar u\le \deg s+rLq+p-1 .
\]
Subtracting $\deg s$ gives the asserted uniform bound.
\end{proof}

Since $p\ge\delta L$, the bound in \lem{lem:degree} is at most
$(1+rq/\delta)p$. This is condition (ii) of \prop{prop:max}.
As $L$ tends to infinity, the chosen primes are unbounded. We have
therefore proved \thm{thm:primary} assuming \prop{prop:structure}.

\lead{The remaining task.}
We must produce the data of \prop{prop:structure}. Two features guide
the construction. The differential equation must be fixed as $p$ varies,
so that its matrix $A$ gives a fixed list of rational roots. Also,
a single integer $d_L$ must work for \emph{all} $j\le L$, since the same
prime must serve throughout the determinant argument.

\paperbreak
\section{Short relations from prime congruences}\label{sec:rank}

We turn to the proof of \prop{prop:structure}. The next lemma is the
point at which the strict inequality $\rho(a)<e$ is essential. Its useful
feature is that the length of the initial segment does not depend on the
number of sequences.

\begin{lemma}[Detection of relations]\label{lem:rank}
Fix $A_0\ge0$ and $0<t<1$. There is an integer $K$ with the following
property. Let $R\ge1$ be an integer and let $u_i\colon\N\to\Z$ be a
finite family satisfying, for all $n\in\N$ and all primes $p>R$,
\[
    |u_i(n)|\le e^{A_0R+tn},\qquad
    u_i(n+p)\equiv u_i(n)\pmod p .
\]
If a rational linear combination of the $u_i$ vanishes for
$0\le n<KR$, it vanishes identically.
\end{lemma}

\begin{proof}
Suppose a combination first becomes nonzero at $m\ge R$.
Include in our list the shifted columns
\[
                n\longmapsto u_i(n+j)\qquad(0\le j<R)
\]
and keep rows $0,\ldots,m$. Every new column satisfies the same
congruences, and we can replace $A_0$ by $A_0+t$ in the size bound.

Choose $d$ columns that form a basis of the column space of this finite
array. Among their nonsingular $d\times d$ minors, take one with row
indices $n_1,\ldots,n_d$ whose sum $S$ is minimal. Denote its determinant
by $\Delta_0$.

\lead{A lower bound for the determinant.}
For a prime $p>R$, replace each selected row with $n_i\ge p$ by the
difference between that row and row $n_i-p$ of the original array.
The latter row need not be among the selected rows. Expanding the
determinant by multilinearity shows that it stays equal to $\Delta_0$.
Every term that uses at least one earlier row is zero by minimality of
$S$. Each differenced row is divisible by $p$. Taking all primes gives
\begin{equation}\label{eq:detrank}
               \prod_{i=1}^d\ \prod_{R<p\le n_i}p\ \mid\ \Delta_0 .
\end{equation}
Choose $t<u<1$. The prime number theorem gives
$\vartheta(y)\ge uy-O(1)$ and $\vartheta(R)=O(R)$. Taking logarithms
and bounding the determinant by its expansion yields
\[
       uS-O(Rd)\le\log|\Delta_0|
          \le \log(d!)+(A_0+t)Rd+tS .
\]
Since the row indices are distinct, $S\ge d(d-1)/2$. Hence the term
$\log(d!)$ may be absorbed into $(u-t)S/2+O(d)$, giving
\[
                 S=O(Rd),\qquad d=O(R),\qquad S=O(R^2).
\]

\lead{Why the shifts improve the bound.}
Suppose $l$ is the first nonzero index of some vector in the column
space. Write the vector as a combination of the basis columns,
and express row $l$ of those columns in terms of the selected rows.
A nonzero coefficient on a later row would let us replace that row by
row $l$ and obtain a nonzero determinant with smaller $S$. Earlier rows
give zero on the combination. Thus $l$ itself must be among the selected
row indices.

The original combination and its $R-1$ forward shifts have distinct
first nonzero indices $m,m-1,\ldots,m-R+1$. They all occur among the
$n_i$. Thus $R(m-R+1)\le S=O(R^2)$, and $m=O(R)$. Enlarging the
constant to include $m<R$ proves the lemma.
\end{proof}

\paperbreak
\subsection{Transferring the estimate to the difference series}

Fix $B\ge0$ and $0<t<1$ such that $|a_n|\le e^{B+tn}$ for all $n$.
These exist by the strict root-growth hypothesis.
For $R\ge1$ consider the series
\begin{equation}\label{eq:columns}
                   x^i\B_jg,\qquad 0\le i,j\le R ,
\end{equation}
viewed as columns of coefficients. The bound in
\sref{sec:difference} allows $b_n$ to grow faster than $e^n$.
To use \lem{lem:rank} with an exponent below one, we first undo
the Newton transform on the columns.

\begin{lemma}\label{lem:columns}
For a constant $K$ independent of $R$, every rational relation among
the columns \eqref{eq:columns} is determined by their first $KR$
coefficients. For each fixed $K'$, all entries of their first $K'R$
rows have size at most $e^{O_{K'}(R)}$.
\end{lemma}

\begin{proof}
For any sequence $w$ write $\mathcal N(w)_n=(\Delta^n w)_0$.
For $j\le R$ put
\[
        u_j(n)=
        \begin{cases}
          \binom nj(\Delta^j a)_{n-j},&n\ge j,\\
          0,&n<j .
        \end{cases}
\]
Newton inversion applied to $\Delta^j a$ gives
\[
 u_j(n)=\binom nj\sum_{l=0}^{n-j}\binom{n-j}l b_{j+l}
        =\sum_{k=0}^n\binom nk\binom kj b_k
        \qquad(n\ge j).
\]
The last formula holds for $n<j$ as well. Consequently
$\mathcal N(u_j)_n=\binom nj b_n$. Shifting the order of the difference
now gives the exact identity
\begin{equation}\label{eq:transfer}
      [x^{R+n}]\,x^i\B_jg
         =\binom{R+n-i}{j} b_{R+n-i}
         =\mathcal N(\Delta^{R-i}u_j)_n .
\end{equation}

Here $n\ge0$. The last equality uses
$\mathcal N(\Delta^s w)_n=\mathcal N(w)_{n+s}$. This is the reason for
dropping the first $R$ rows in \eqref{eq:transfer}. After that point
each shift $x^i$ becomes a nonnegative order of differencing.

For $p>R$, the sequence $u_j$ is periodic modulo $p$ with period $p$
on $n\ge R$.
Indeed, $p\nmid j!$ gives $\binom{n+p}j\equiv\binom nj\pmod p$, and
all indices of $a$ involved in $\Delta^j a$ are nonnegative.
The same congruence holds for $\Delta^{R-i}u_j$ on this range.

To estimate the size, choose $t<t'<1$ and put $\eta=t'-t$. We have
\[
 |(\Delta^j a)_m|\le e^{B+tm}(1+e^t)^j,\qquad
             \binom nj\le\eta^{-j}(1+\eta)^n\le\eta^{-j}e^{\eta n}.
\]
Together these give $|u_j(n)|\le \exp(O(R)+t'n)$. Another $R-i$ differences cost a factor at most
$(1+e^{t'})^{R-i}$. Thus
$|(\Delta^{R-i}u_j)_{n+R}|\le\exp(O(R)+t'n)$, uniformly in $i,j$.
Apply \lem{lem:rank} to the columns
$n\mapsto(\Delta^{R-i}u_j)_{n+R}$, with constant $K_0$.

If a combination of \eqref{eq:columns} vanishes on its first
$(K_0+2)R$ rows, delete the first $R$ rows. By \eqref{eq:transfer} and
the triangular inversion \eqref{eq:newton}, the same combination of
$\Delta^{R-i}u_j$ vanishes on its first $(K_0+1)R$ entries.
Drop a further $R$ entries and invoke \lem{lem:rank}. The combination
of the source sequences is therefore zero everywhere. Applying the
Newton transform again recovers the asserted relation in every row. The second follows at once from
$|b_n|\le e^B(1+e^t)^n$ and $\binom nj\le2^n$.
\end{proof}

\paperbreak
\subsection{A companion equation}

Fix $K$ as in \lem{lem:columns} and take $R\ge K$. Consider the columns
$x^i\theta^j g$ for $0\le i\le R$, $0\le j\le K$. Expanding $T^j$
in the binomial basis expresses each column as an integer combination
of \eqref{eq:columns}. There are $(R+1)(K+1)$ columns and only $KR$
initial rows, so there is a nontrivial rational relation on these rows.
By the lemma it holds on every row. Clearing denominators gives a
differential equation over $\Z[x]$.

Choose one of least order $r$. Since $g\ne0$, $r\ge1$. Write it as
\[
                Q\theta^r g=\sum_{i=0}^{r-1}c_i\theta^i g,
              \qquad Q\ne0,\quad Q,c_i\in\Z[x] .
\]
This gives $Q\theta Y=CY$ with the companion matrix
\begin{equation}\label{eq:companion}
 C=\begin{pmatrix}
  0&Q& &0\\
   &\ddots&\ddots&\\
   0& &0&Q\\
   c_0& c_1&\cdots&c_{r-1}
 \end{pmatrix}.
\end{equation}
When $r=1$ only the last row is present. Minimality of $r$ gives
independence of the entries of $Y$ over $\Qx$. We still have to show
that $\deg c_i\le\deg Q$. We first obtain the denominator bound without
assuming this inequality.

\section{A common denominator and the degree bound}\label{sec:height}

Set $q=\deg Q$ and let $M_0\ge1$ bound the degrees of $Q$ and of all
entries of $C$. The variable $L$ will tend to infinity. The numbers
$r,M_0$ and the equation \eqref{eq:companion} are fixed.

\subsection{The cost of repeated differentiation}

Define polynomial rows by $P_0=e_0$ and
\begin{equation}\label{eq:rec}
         P_{j+1}=Q\theta P_j-j(Q+\theta Q)P_j+P_j C.
\end{equation}
The identity $(j+1)\B_{j+1}=(\theta-j)\B_j$ implies inductively that
\begin{equation}\label{eq:raw}
         j!Q^j\B_jg=P_jY,\qquad P_j\in\Z[x]^{1\times r},
                                      \qquad\deg P_j\le jM_0 .
\end{equation}
Indeed, applying $Q\theta$ to the equality in \eqref{eq:raw}
differentiates $Q^j$ as well as $\B_jg$. Moving the term from $Q^j$
to the other side contributes $-j(\theta Q)P_j$, and the $-j$ in the
operator contributes $-jQP_j$.

For $0\le j\le L$ put
\[
                 V_{j,L}=\frac{Q^{L-j}P_j}{j!}.
\]
Then $Q^L\B_jg=V_{j,L}Y$ and $\deg V_{j,L}\le LM_0$.
The rows $V_{j,L}$ have a common denominator $L!$. Its logarithm is
of order $L\log L$. To apply \lem{lem:good} we need a bound of order
$L$ for the logarithm. The next two lemmas provide it.

Taking the product of $L+1$ separate exponential denominators could
give a bound of size $e^{O(L^2)}$. We will instead estimate the
denominator of \emph{every subset sum} of the rows. A pairing argument
then gives an exponential common denominator at the cost of only a
factor of two in the logarithm.

\paperbreak
\subsection{From one subset to all the rows}

\begin{lemma}[A small relation for each subset]\label{lem:small}
For every subset $I\subseteq\{0,\ldots,L\}$, put $u_I=\sum_{j\in I}\B_jg$.
There exist a nonzero polynomial $V\in\Z[x]$ and a row $W$ over $\Z[x]$
such that
\[
                     V u_I=WY,\qquad 0<|\lc V|\le e^{O(L)} .
\]
The constant is uniform in the choice of $I$.
\end{lemma}

\begin{proof}
Choose $R$ to be a fixed integer multiple of $L$ large enough that
$R\ge LM_0$ and $R\ge r$. Look for a relation $V u_I=W Y$ in which
the $r+1$ polynomial entries of $(V,W)$ each have degree at most $2R$.
This gives $a=(r+1)(2R+1)$ unknown integers. By \lem{lem:columns}
with parameter $2R$, it suffices to impose the first $2KR$ coefficient
equations. Their entries are bounded by $e^{O(R)}$. To check this, expand
each $\theta^i g$ in the fixed binomial basis for $i<r$, and note that
summing over $I$ costs at most a factor $L+1$.

There are at least $R$ linearly independent solutions over $\Q$.
One is
\[
        (V,W)=\left(L!Q^L,\ L!\sum_{j\in I}V_{j,L}\right).
\]
Multiply this solution by $1,x,\ldots,x^{R-1}$. The resulting vectors
are independent since their first components have distinct degrees.
These large solutions serve only to count the free variables.

Retain $b$ independent equations, so $a-b\ge R$. The integer points of
$[0,H_0]^a$ have at most $(H_0 e^{O(R)})^b$ different images under this
system. For $H_0=\lceil e^{C_1R}\rceil$ and a sufficiently large fixed
$C_1$, this is smaller than $(H_0+1)^a$, since $b=O(R)$.
Subtract two points with the same image. The resulting nonzero integer
solution has coefficients bounded by $H_0$. Its first component $V$
cannot vanish, because $WY=0$ would force $W=0$.
\end{proof}

\begin{lemma}[Clearing all rows at once]\label{lem:common}
There is a positive integer $d_L\le e^{O(L)}$ such that all entries of
$d_L V_{j,L}$ belong to $\Z[x]$ for $0\le j\le L$.
\end{lemma}

\begin{proof}
Let $d(I)$ be the least common denominator of the coefficients of
$\sum_{j\in I} V_{j,L}$. By \lem{lem:small} and the independence of $Y$,
\[
                 V\sum_{j\in I} V_{j,L}=Q^L W .
\]
In particular $d(I)$ divides $|\lc V|$. To see this prime by prime,
extend $v_p$ to rational polynomials by taking the minimum over their
coefficients. Multiplicativity follows by clearing integer denominators.
Each entry of the sum has valuation at least $-v_p(V)$, and
$v_p(V)\le v_p(\lc V)$. Thus $\log d(I)=O(L)$ uniformly in $I$.

Let $d_L$ be the least denominator of all rows together.
Fix $p\mid d_L$ and write $a_p=v_p(d_L)$. Pick a row $V_{j,L}$
with a coefficient of valuation $-a_p$. Pair every subset omitting $j$
with the subset obtained by adjoining $j$. The two sums differ in this
coefficient by a number of valuation $-a_p$. At least one member of
each pair must therefore have $v_p(d(I))=a_p$.
Averaging over the $2^{L+1}$ subsets gives
\[
 \frac12\log d_L
   \le \frac{1}{2^{L+1}}\sum_I\sum_{p\mid d_L} v_p(d(I))\log p
   =\frac{1}{2^{L+1}}\sum_I\log d(I)=O(L).
\]
The pairing depends on $p$, but the average is the same for all primes.
\end{proof}

\paperbreak
\subsection{Why the companion matrix is bounded at infinity}\label{sec:regular}

\begin{lemma}\label{lem:regular}
In \eqref{eq:companion}, every $c_i$ has degree at most $q=\deg Q$.
\end{lemma}

\begin{proof}
By \lem{lem:common} applied with $L=j$, for every $j\ge1$ we have
\begin{equation}\label{eq:factory}
                    \frac{d_j}{j!}P_j\in\Z[x]^{1\times r},
                              \qquad d_j\le e^{O(j)} .
\end{equation}
Thus any nonzero coefficient $w$ of $P_j$ must satisfy
$|w|\ge j!/d_j$. We show that an entry of excessive degree in the last
row of $C$ would produce a nonzero coefficient of merely exponential
size for every $j$.

Suppose
\[
         \sigma=\max_{0\le i<r,\ c_i\ne0}
                      \frac{\deg c_i-q}{r-i}>0 .
\]
Give the monomial $x^k$ in coordinate $i$ of a row weight $k+\sigma i$.
In \eqref{eq:rec} the terms outside $P_j C$ increase weight by at most
$q$. The superdiagonal of $C$ advances one coordinate and contributes
at most $q+\sigma$. The term from $c_i$ moves from coordinate $r-1$
to coordinate $i$, increasing weight by at most
\[
          \deg c_i+\sigma(i-r+1)\le q+\sigma .
\]
For example, when $r=2$, the term $c_0$ moves one place to the left.
The inequality $\deg c_0-\sigma\le q+\sigma$ requires
$\sigma\ge(\deg c_0-q)/2$. In general the same comparison explains
the denominator $r-i$ in the definition of the slope.

By induction the weight of $P_j$ is at most $j(q+\sigma)$.
Let $w_j$ be the row of coefficients at exactly that weight. A missing
or nonintegral exponent contributes zero. Only multiplication by $C$
can reach the new weight bound, so
\[
                       w_0=e_0,\qquad w_{j+1}=w_j C_* ,
\]
where $C_*$ has $\lc Q$ on its superdiagonal, and its last row has
$\lc c_i$ precisely at the indices attaining the maximum in $\sigma$.
All other entries are zero.

Let $i_0$ be the first nonzero column of the last row of $C_*$.
Until step $i_0$ the row $e_0$ simply shifts to the right, acquiring
a factor $\lc Q$ at each step. The span of $e_{i_0},\ldots,e_{r-1}$
is invariant under right multiplication by $C_*$. The restriction
is invertible, with determinant $\pm(\lc Q)^{r-1-i_0}\lc c_{i_0}$.
Thus $w_j\ne0$ for every $j$. Since $C_*$ is fixed, each entry of $w_j$
has absolute value at most $C_2^j$ for some constant $C_2$. Now
\eqref{eq:factory} forces $j!\le d_j C_2^j$ for all $j\ge1$, a contradiction.
\end{proof}

This proves part (a) of \prop{prop:structure}. Use $M_0=q$ in the
degree induction in \eqref{eq:raw}, even when $q=0$. Part (b) follows
from \lem{lem:common} with $W_j=d_L V_{j,L}$.

\subsection{The first row at infinity}

Now apply the identity for $\lambda$ in \lem{lem:top} to
$F(T)=\binom Tj$ and $u=g$. This identity uses only part (a).
Evaluating $W_j/H$ at infinity yields
\begin{equation}\label{eq:firstrow}
      e_0\binom Aj=\frac{[x^{Lq}]W_j}{d_L(\lc Q)^L}
                          \qquad (0\le j\le L).
\end{equation}
In particular, these first rows have a common denominator of at most
exponential growth.

\paperbreak
\section{Why the matrix at infinity has rational eigenvalues}\label{sec:split}

By the superdiagonal in \eqref{eq:companion}, $e_0 A^i=e_i$ for
$0\le i<r$. The polynomial $T^i\binom Tj$ is integer-valued and has
degree at most $i+j$, so $e_i\binom Aj$ is an integer combination of
the rows $e_0\binom Ak$ for $k\le i+j$. Using \eqref{eq:firstrow} at
length $L+r$ proves that for some constant $c_2\ge0$ and every $L\ge1$
there is an integer $D_L$ such that
\begin{equation}\label{eq:matrixden}
        1\le D_L\le e^{c_2 L},\qquad
                  D_L\binom Aj\in M_r(\Z)\qquad(0\le j\le L).
\end{equation}
One may take $D_L=d_{L+r}|\lc Q|^{L+r}$.

\lead{The idea.}
For a scalar $\alpha$, a collision $a+b\alpha=a'+b'\alpha$ between
two distinct integer pairs would prove rationality. For a matrix we
can instead force the \emph{product} of the differences to vanish.
This gives precisely the polynomial needed in part (c).

\begin{lemma}[A split annihilator]\label{lem:vander}
Let $A\in M_r(\Q)$ satisfy \eqref{eq:matrixden}. There are rational
numbers $\alpha_1,\ldots,\alpha_s$ such that
$\prod_{\nu=1}^s(A-\alpha_\nu I_r)=0$.
\end{lemma}

\begin{proof}
Choose an integer $R>2\exp(4(c_2+1))$. For a positive integer $h$
to be chosen, let $\ell_1,\ldots,\ell_n$ enumerate the $n=Rh$ polynomials
\[
           \ell_{a,b}(T)=a+bT,\qquad 0\le a<h,\quad 0\le b<R .
\]
Set $s_0=n(n-1)/2$. The ordinary Vandermonde identity, with the monomial
basis replaced by the binomial basis, gives
\begin{equation}\label{eq:vander}
 V(T):=\det\left(D_n\binom{\ell_i(T)}j\right)_{
                \substack{1\le i\le n\\ 0\le j<n}}
        =\frac{D_n^n}{\prod_{j=0}^{n-1}j!}
                   \prod_{i<k}(\ell_k(T)-\ell_i(T)).
\end{equation}
The change of basis is triangular, with diagonal $1/j!$.
We take the determinant in $\Q[T]$ before setting $T=A$.

Each polynomial $\binom{\ell_i(T)}j$ is integer-valued of degree at most
$j$. By \eqref{eq:matrixden}, after substitution every entry of the
determinant on the left becomes an integer matrix. Expanding the
determinant as a signed sum of products therefore gives $V(A)\in M_r(\Z)$.

Use the maximum absolute row-sum norm, which is submultiplicative and
satisfies $\|I_r\|=1$. Choose $h\ge R\|A\|$. Then
$\|\ell_k(A)-\ell_i(A)\|\le 2h$. To bound the denominator on the right of
\eqref{eq:vander}, observe that
\[
 \log\frac{n^{s_0}}{\prod_{j=0}^{n-1}j!}
      =\sum_{k=1}^{n-1}(n-k)\log(n/k)
      \le n\log(n^n/n!)\le n^2 ,
\]
using $n!\ge(n/e)^n$. Consequently
\[
     \|V(A)\|\le e^{(c_2+1)n^2}\left(\frac{2h}{n}\right)^{s_0}
               =e^{(c_2+1)n^2}(2/R)^{s_0}<1 ,
\]
since $n^2\le4s_0$ for $n\ge2$. An integer matrix of norm less than
one must be zero.

The polynomials $\ell_i$ are pairwise distinct. Every difference in
\eqref{eq:vander} is a nonzero constant or a nonzero rational multiple
of $T-\alpha$ with $\alpha\in\Q$. Removing scalar factors from
$V(A)=0$ gives the asserted product. We retain all multiplicities.
\end{proof}

\paperbreak
\begin{proof}[Completion of the proof of \thm{thm:primary}]
Sections~\ref{sec:rank} and \ref{sec:height} established parts (a)
and (b) of \prop{prop:structure}. Formula \eqref{eq:matrixden} and
\lem{lem:vander} establish part (c). For each $L$ large enough,
\lem{lem:good} supplies a prime $p\ge\delta L$ and
\eqref{eq:family} gives $\UU_p$.
The degree bound in \lem{lem:degree} is linear in $p$. By
Lemmas~\ref{lem:top} and \ref{lem:stable}, the operation
$u\mapsto xF(\theta)u$ stays in $\UU_p$ for every $F\in\mathcal D_p$
divisible by the same $\Phi$. Hence \prop{prop:max} gives $g\in\Z[x]$.

If $b_j=0$ for $j>D$,
the polynomial in the theorem is explicitly
\[
                       P(T)=\sum_{j=0}^{D} b_j\binom Tj .
\]
By \eqref{eq:newton}, this gives $P(n)=a_n$ even when $n<D$, since
$\binom nj=0$ for $j>n$.
\end{proof}

\section{Sharpness at the endpoint}\label{sec:endpoint}

We give the construction to make the strict inequality in the theorem
transparent. The idea of choosing the Newton coefficients successively
goes back to Hall \cite[p.~76]{Hall}. Let
$\ell_j=\lcm(1,\ldots,j)$ for $j\ge1$ and $\ell_0=1$.

\begin{proposition}\label{prop:endpoint}
There is an integer sequence satisfying \eqref{eq:all} for which
$\ell_n\le a_n<2\ell_n$ for every $n\ge0$. It has
$\lim_{n\to\infty}|a_n|^{1/n}=e$ and is not eventually polynomial.
\end{proposition}

\begin{proof}
Define $c_n$ successively. Given $c_0,\ldots,c_{n-1}$, put
\[
      s_n=\sum_{j<n}c_j\binom nj,\qquad
      c_n=\ell_n\left(1-\left\lfloor s_n/\ell_n\right\rfloor\right),
      \qquad a_n=s_n+c_n .
\]
Since the coefficient of $c_n$ in the Newton sum is one, this places
$a_n$ in the desired interval without changing any earlier value.

To verify every congruence, apply Vandermonde's convolution and the
identity $i\binom ki=k\binom{k-1}{i-1}$. They give
\[
  \ell_j\left(\binom{n+k}j-\binom nj\right)
        =\sum_{i=1}^j\binom n{j-i}\frac{\ell_j}{i}
                       k\binom{k-1}{i-1}\qquad(k\ge1).
\]
Since $i\le j$, the ratio $\ell_j/i$ is integral. Thus the right side is
divisible by $k$. Using $\ell_j\mid c_j$ and summing up to $n+k$
proves \eqref{eq:all}. Finally,
$\log\ell_n=\sum_{p^k\le n}\log p\sim n$ by the prime number theorem.
The bounds on $a_n$ imply the asserted limit, whereas every nonzero
polynomial sequence has root growth one.
\end{proof}

\noindent
This completes the proof of Corollary~\ref{cor:ruzsa}. The first few steps illustrate the construction. The column $s_n$
is the value forced by previous choices. Adding a multiple of $\ell_n$
puts the new value in $[\ell_n,2\ell_n)$ and leaves all earlier values
unchanged.
\begin{center}
\small\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}lrrrrrrrrr@{}}
\toprule
$n$&0&1&2&3&4&5&6&7&8\\
\midrule
$\ell_n$&1&1&2&6&12&60&60&420&840\\
$s_n$&0&1&1&7&13&21&391&$-797$&5097\\
$c_n$&1&0&2&0&0&60&$-300$&1260&$-4200$\\
$a_n$&1&1&3&7&13&81&91&463&897\\
\bottomrule
\end{tabular}
\end{center}

\paperbreak
\pdfbookmark[1]{Formal verification}{verification}
\section*{Formal verification}

The accompanying Lean~4 development proves the prime-step theorem, its
all-moduli consequence and the endpoint example. It uses Lean~4.37.1 with
Mathlib at commit \texttt{58f6e1abecd1}. The single-file version,
\file{RuzsaStandalone.lean}, imports only Mathlib.
The table gives declaration names without namespace prefixes and
line numbers in this file.

\begin{center}
\small\renewcommand{\arraystretch}{1.07}
\begin{tabular*}{.99\linewidth}{@{\extracolsep{\fill}}llr@{}}
\toprule
\tabhead{Statement} & \tabhead{Lean declaration} & \tabhead{Line}\\
\midrule
\thm{thm:primary} & \file{primary\_pseudo\_polynomial} &5971\\
Corollary~\ref{cor:ruzsa}, first assertion &\file{ruzsa\_conjecture} &5980\\
Endpoint in \prop{prop:endpoint} &\file{ruzsa\_sharpness} &6131\\
\midrule
\lem{lem:digits}, two digits &\file{binom\_p\_lift\_nat}&4861\\
\prop{prop:max}, maximal degree &\file{peak\_obstruction}&5042\\
\lem{lem:degree}, degree bound &\file{peak\_bound}&5571\\
\lem{lem:rank}, initial segment &\file{early\_rank}&772\\
\lem{lem:common}, denominator &\file{common\_dvd\_raw}&2291\\
\lem{lem:regular}, degree of the system &\file{regular\_natDegree}&2728\\
\lem{lem:vander}, rational roots &\file{matrix\_vandermonde\_annihilator}&4115\\
\bottomrule
\end{tabular*}
\end{center}

The formal proof clears denominators in identities involving rational
rows. Its predicate \file{PeakTop} allows a denominator whose leading
coefficient is prime to $p$, together with a constant factor. The powers
of $Q$ used here suffice since the selected primes avoid $\lc Q$.
The actual degree estimate proved here, $p-1+rLq$, implies the slightly
looser bound $p+(r+1)Lq$ used in Lean.

To recheck the proof in the accompanying project, run
\begin{center}
\small\file{lake env lean -DwarningAsError=true RuzsaStandalone.lean}
\end{center}

The only axioms reported for the three results are
\file{propext}, \file{Classical.choice} and \file{Quot.sound}.
The paper and its formalization were developed with AI assistance.
The accompanying archive describes how to check the exported proof
terms independently.

\pdfbookmark[1]{References}{bibliography}

\end{document}